\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.89in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{txfonts,tgtermes}
\usepackage[scale=.91]{tgheros}
\usepackage{microtype,xcolor,graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={The magnetization jump in long-range transverse Ising chains with gaps in the interaction},pdfauthor={Mark Gladden - Astra 6.3}}
\definecolor{sea}{HTML}{006963}
\definecolor{rust}{HTML}{AA481A}
\definecolor{ink}{HTML}{203954}
\definecolor{grid}{HTML}{A7B6C3}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Drel}{\mathcal D}
\newcommand{\calF}{\mathcal F}
\newcommand{\calH}{\mathcal H}
\newcommand{\Jc}{J_{\rm c}}
\newcommand{\mc}{m_{\rm c}}
\newcommand{\fr}{\mathrm f}
\newcommand{\arxref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]
\title{The magnetization jump in long-range transverse Ising chains\\with gaps in the interaction}
\author{Mark Gladden - Astra 6.3\\[2pt]\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For each $k\ge1$ retain either distance $r$ in $\{2k-1,2k\}$ with weight $2a/r^2$, where $a>0$, and remove the other. We prove that every connected Ising chain of this form obeys the same jump law as the chain with all weights $a/r^2$. At fixed finite transverse field, the onset coupling $\Jc$ and spontaneous magnetization $\mc$ there satisfy $2\Jc a\mc^2=1$. For a general summable ferromagnetic kernel $K$, order occurs at some finite spatial coupling $J$ exactly when the lower logarithmic growth rate $C$ of $\sum_r\min(r,n)K_r$ is positive. For $0<C<\infty$, the right derivative of the pressure at zero longitudinal field jumps at onset. In this regime a positive clipped lower moving average $B$ of $r^2K_r$ gives $1/C\le 2\Jc\mc^2\le 1/B$ on the connected chain. The proof removes interactions between separated windows to exclude interfaces and controls the Fourier coefficients of a single random cluster on common time slices. We also determine the leading open-boundary pressure deficit at zero field for interactions of divergent first moment and, under a covariance condition, the next term at fixed nonzero longitudinal field.
\end{abstract}

\section{Which distances determine the jump?}\label{sec:main}
A domain in a one-dimensional ferromagnet pays for bonds that cross its ends. In the inverse-square chain this cost grows logarithmically, on the same scale as the entropy of possible positions of an interface. The resulting jump in spontaneous magnetization is the Thouless effect \cite{Thouless,ACCN}. The energy argument suggests that only an aggregate of the couplings should matter. There is a difficulty with this suggestion. An aggregate may be large while two sets of sites of substantial density have no bonds between them. For instance, a tail carried by even distances cannot connect the two parities.

We consider Pauli matrices $X_i,Z_i$ on the sites of $[1,n]\cap\Z$, with inverse temperature absorbed into the fields and couplings. The exponent of the free Gibbs matrix is
\begin{equation}\label{eq:model}
 -H_n(h)=g\sum_i X_i+J\sum_{1\le i<j\le n}K_{j-i}Z_iZ_j+h\sum_i Z_i ,
 \qquad g,J\ge0,\quad K_r\ge0,\quad S_K=\sum_{r\ge1}K_r<\infty .
\end{equation}
All parameters are finite. Put $F_n(h)=\log\tr e^{-H_n(h)}$ and
\[
 p(h)=\lim_{n\to\infty}\frac{F_n(h)}n,\qquad
 m(J,g)=p'(0+),\qquad \Jc=\inf\{J>0:m(J,g)>0\}.
\]
We first vary $J$ at fixed $g$. We use $\inf\varnothing=\infty$ and write $\mc=m(\Jc,g)$ at finite onset. The two tail coefficients are
\begin{align}
 E(x)&=\sum_{r\ge1}\min(r,x)K_r,\qquad
 C=\liminf_{n\to\infty}\frac{E(n)}{\log n},\label{eq:E}\\
 B&=\sup_{M,p_0\in\N}\ \liminf_{r\to\infty}
 \frac{1}{p_0}\sum_{j=0}^{p_0-1}\min\{M,(r+j)^2K_{r+j}\} .\label{eq:B}
\end{align}
We use natural logarithms and $\N=\{1,2,\ldots\}$. The block length and clipping height in \eqref{eq:B} are fixed before taking the lower limit. This order allows arbitrarily large enhancements while requiring a uniformly distributed part of the tail.

\begin{theorem}[Ordering and lower bound]\label{thm:A}
At each fixed $g\ge0$, $0<\Jc<\infty$ if $C>0$, including $C=\infty$. If $C=0$ there is no order at any finite $J$. Whenever $C<\infty$ and $m(J,g)>0$,
\begin{equation}\label{eq:gap}
                         2JCm(J,g)^2\ge 1.
\end{equation}
In particular, if $0<C<\infty$ then $\mc>0$ and \eqref{eq:gap} holds at $\Jc$.
\end{theorem}

\begin{theorem}[Two-sided bound and equality]\label{thm:B}
Suppose $\gcd\{r:K_r>0\}=1$ and $0<B\le C<\infty$. Then
\begin{equation}\label{eq:two}
 \frac1C\ \le\ 2\Jc\mc^2\ \le\ \frac1B .
\end{equation}
In particular $2\Jc B\mc^2=1$ when $B=C$. The bounds also hold at the infimum $J_\star$ of the ordered set on a continuous path $g\colon(0,\infty)\to[0,\infty)$ if that set is nonempty, with $J_\star$ and $m_\star=m(J_\star,g(J_\star))$ in place of $\Jc$ and $\mc$.
\end{theorem}

For $H_{\rm phys}=-\Gamma\sum X_i-J_0\sum_{i<j}K_{j-i}Z_iZ_j$, with $J_0>0$ and $\Gamma\ge0$, use $J=\beta J_0$, $g=\beta\Gamma$. On a connected chain with $0<B=C<\infty$, a finite first onset $\beta_\star$ gives $2J_0 Bm_\star^2=1/\beta_\star$.

Whenever $C>0$, the ordered set on this path is nonempty for all sufficiently small $\Gamma$. Indeed, choose $J_1$ with $m(J_1,1)>0$ by Theorem~\ref{thm:A}. For $0<\Gamma\le J_0/J_1$, taking $\beta=1/\Gamma$ gives $g=1$ and $J\ge J_1$, hence order by monotonicity at fixed $g$. For $\Gamma=0$ use Theorem~\ref{thm:A} directly. The small-$J$ bound in Section~\ref{sec:cylinder} keeps the infimum positive. This gives a sufficient range without assuming monotonicity along the physical path or taking a zero-temperature limit.

\subsection{Examples and normalization}
For $0<b<B$, there is a bounded sequence $q_r$ with
\begin{equation}\label{eq:disc}
 0\le q_r\le \min\{M,r^2K_r\},\qquad
 \sup_{u\le v}\left|\sum_{r=u}^v(q_r-b)\right|<\infty.
\end{equation}
Indeed, choose $M,p_0$ so all sufficiently late windows have clipped mean at least $b$. Divide the tail into consecutive $p_0$-blocks and scale the entries down proportionally within each to give exact mean $b$. Set $q_r=0$ on the finite head. Only the end blocks and the head contribute to the discrepancy. Partial summation gives $E(n)\ge\sum_{r\le n}q_r/r=b\log n+O_b(1)$, hence $B\le C$.

If $r^2K_r\to a\in(0,\infty)$, harmonic summation gives $B=C=a$. More generally this holds when $\liminf r^2K_r=C=a$, by taking single-entry windows. The following family has $\liminf r^2K_r=0$ and the same jump law. From every pair $\{2k-1,2k\}$ retain either distance $r$, with $K_r=2a/r^2$, and set the other coupling to zero. Allow a finite change at distance one to give it any positive coupling. For this example $r^2 K_r-a$ has bounded interval sums and $n\sum_{r>n}K_r=O(1)$. Taking $M\ge 2a$ and then letting the window length grow gives $B=a$. Partial summation gives $C=a$. Thus $2\Jc a\mc^2=1$ for every connected choice, even without periodicity. The identity specifies the product, leaving the individual values of $\Jc$ and $\mc$ undetermined.

One can even add $\log^2(n_i)/n_i$ at $n_i=\lceil e^{t_i}\rceil$, with $t_1\ge10$ and $t_{i+1}=t_i^4$. These additions are summable and make $\limsup E(n)/\log n=\infty$. At $n=\lfloor e^{t_i^3}\rfloor$ the past additions cost $O(t_i^2)$ and the future ones $O(e^{t_i^3-t_i^4}t_i^8)$. Thus $C=a$ still, and monotonicity and $B\le C$ retain equality. Related separated enhancements for the lower bound appear in Pei \cite[Remark 1.4]{PeiGap}.

For an example with $B<C$, choose $r_k\in\{2k-1,2k\}$ and put $K_{r_k}=2a_k/r_k^2$, with the other entry zero. On $2^j\le k<2^{j+1}$ set $a_k=1$ for even $j$ and $a_k=2$ for odd $j$. Take $r_1=1$ to ensure connectivity. With $M=4$, a window of length $p_0$ has mean at least $1-2/p_0$ by counting complete pairs. Conversely, for each fixed window length, averaging over starts in arbitrarily long runs with $a_k=1$ gives a limiting mean of one before clipping. Thus $B=1$. Each complete dyadic range contributes
$\sum_{k=2^j}^{2^{j+1}-1}2a_k/r_k=a_{2^j}\log 2+O(2^{-j})$
to the first moment. The last incomplete range and $n\sum_{r>n}K_r$ cost $O(1)$, so $E(n)=\tfrac32\log n+O(1)$. Theorem~\ref{thm:B} gives $2/3\le2\Jc\mc^2\le1$.

If the support has gcd $s>1$, the Hamiltonian splits into $s$ independent chains \cite[Supplement, Sec.~II]{WLCY} (see also \cite[Remark 5.2]{PeiGap}). Their lengths differ by at most one, so the per-site pressure and the magnetization are exactly those of $\widetilde K_r=K_{sr}$. Use the coefficients of that kernel in Theorem~\ref{thm:B} whenever its hypotheses hold. Figure~\ref{fig:parity} shows why a single finite-range interaction can matter even though neither raw tail coefficient sees it.

\begin{figure}[tb]
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\node[ink,font=\footnotesize\sffamily\bfseries,anchor=west] at (-.16,1.04) {Interaction graph};
\node[ink,font=\footnotesize\sffamily\bfseries] at (8.8,1.04) {Kernel};
\node[ink,font=\footnotesize\sffamily\bfseries] at (12.65,1.04) {Jump product};
\draw[grid] (-.12,.8)--(14.22,.8);
\draw[grid!65] (-.12,-.78)--(14.22,-.78);
\foreach \y/\has in {0/0,-1.56/1}{
\begin{scope}[yshift=\y cm]
\ifnum\has=1
 \draw[ink,very thick] (0,0)--(6.16,0);
\fi
\foreach \i in {0,2,...,8}{
 \draw[sea,line width=1pt] (.56*\i,0) .. controls +(0,.68) and +(0,.68) .. ++(1.12,0);
 \draw[rust,line width=1pt] (.56*\i+.56,0) .. controls +(0,-.68) and +(0,-.68) .. ++(1.12,0);
}
\foreach \i in {0,2,...,10}{
 \filldraw[fill=sea,draw=white,line width=.45pt] (.56*\i,0) circle (.088);
 \filldraw[fill=rust,draw=white,line width=.45pt] (.56*\i+.48,-.08) rectangle ++(.16,.16);
}
\node at (8.8,.22) {$K_{2r}=2a/(2r)^2$};
\ifnum\has=0
 \node at (8.8,-.22) {$K_{\rm odd}=0$};
 \node[ink] at (12.65,.18) {$2J_{\rm c}m_{\rm c}^2=2/a$};
 \node[ink,font=\footnotesize\sffamily] at (12.65,-.27) {Two sublattices};
\else
 \node at (8.8,-.22) {$K_1>0,\ K_{2r+1}=0$};
 \node[ink] at (12.65,.18) {$2J_{\rm c}m_{\rm c}^2=1/a$};
 \node[ink,font=\footnotesize\sffamily] at (12.65,-.27) {One connected chain};
\fi
\end{scope}}
\end{tikzpicture}
 \caption{Two kernels with the same inverse-square tail on even distances. Here $r\ge1$. The arcs show only distance two. In the top chain, relabelling either parity gives $\widetilde K_r=a/(2r^2)$, hence $2\Jc\mc^2=2/a$. In the bottom chain every nearest-neighbor bond has strength $K_1>0$, however small. Now $B=C=a$ on the connected lattice and $2\Jc\mc^2=1/a$. Each product uses that chain's own critical coupling.}\label{fig:parity}
\end{figure}

\subsection{Relation to earlier work}
For the pure inverse square with $J_0=K_1=1$, Fukui and Todo \cite[Sec.~5, Eq.~(40)]{FT} conjectured the relation $2m^2=T_{\rm KT}$ for the squared magnetization density in their Pauli convention.

Humeniuk \cite[Eq.~(5), Sec.~III and Fig.~5]{Hum} used it in simulations. Our observable is a thermodynamic right derivative. We make no claim about periodic finite-size scaling or the convergence of a particular Monte Carlo estimator.

For classical chains Wang, Li, Chen and Yao \cite[Theorems 1--2]{WLCY} gave the ordering criterion and a jump bound in terms of the upper logarithmic growth rate. Pei \cite[Theorem 1.1 and Corollary 1.3(i)]{PeiGap} proved precisely the lower-limit bound \eqref{eq:gap} at $g=0$ and explained the change of integration endpoint used below. We give a finite-cylinder proof uniform in the time mesh. The sufficiency direction for general tails uses the independent-bond result of \cite[Supplement, Eqs.~(S46)--(S47)]{WLCY}.

Bhattacharya \cite{BhJump} proved the classical equality for $r^2K_r\to a\in(0,\infty)$, allowing an arbitrary ferromagnetic finite core. His continuous-time result concerns one spin with an interaction along unbounded time. Here the long bonds run in space and the time circle is compact. Our proof builds on his pressure response, selection of block lengths, interface analysis and normalized random-cluster comparison, together with the sharp variation estimate of \cite[Proposition S1.2]{BhScale}. Our changes address two different effects of gaps. An averaged interaction has to reproduce the energy of the spin profile in the free Gibbs law. It also has to connect the actual random clusters after their locations have been observed. The second conclusion requires control uniform in the displacement of the two blocks.

Sections~\ref{sec:cylinder} and \ref{sec:gap} prove Theorem~\ref{thm:A}. Sections~\ref{sec:surface}--\ref{sec:cut} obtain a constant-sign profile on selected free blocks whenever $2JB m^2>1$. Sections~\ref{sec:fourier} and \ref{sec:transfer} use this profile to prove order at a slightly smaller coupling, which gives Theorem~\ref{thm:B}. The open-boundary law in Section~\ref{sec:surface} also has an application independent of the jump. Section~\ref{sec:next} gives its next term in a nonzero longitudinal field and a sparse counterexample.

\section{Finite cylinders and existence of order}\label{sec:cylinder}
For a vector $u$, $F_n(u)$ uses the field $\sum_i u_i Z_i$ in the exponent. Write $A_r=JK_r$, $W_n=\sum_r\min(n,r)A_r$ and let
\begin{equation}\label{eq:boundary}
 b_i^{(n)}=\sum_{j\notin[1,n]}A_{|i-j|},\qquad
 \sum_{i=1}^n b_i^{(n)}=2W_n .
\end{equation}
We suppress the superscript when the interval is clear. The plus condition means adding $\sum_i b_i Z_i$ to the exponent. Splitting an interval of length $kn$ into $k$ tiles of length $n$ removes bonds of total strength $kW_n-W_{kn}$, by subtracting the within-tile counts at each distance. A perturbation of the exponent changes the partition logarithm by at most its operator norm, by differentiation along the perturbation. Since $W_n=o(n)$ by summability, comparison at common multiples proves existence of $p$ and equality of the plus and free pressures.

\subsection{Comparison and the field derivative}\label{sec:field}
Use $L\ge3$ slices in the Lie--Trotter formula, separating the $X$ term from the diagonal part as in the quantum--classical correspondence \cite{Suzuki}. The $Z$ basis gives an Ising graph with a periodic time coordinate. Horizontal couplings and fields are divided by $L$. The two entries $\cosh(g/L),\sinh(g/L)$ of the one-site exponential give vertical coupling
\[
                        v_L=\tfrac12\log\coth(g/L).
\]
The scalar factor is field independent. At $g=0$ identify the time copies, retaining the labelled horizontal edges. At fixed spatial volume a diagonal insertion at one slice converges to its Gibbs expectation. Throughout we take the time limit at fixed spatial volume unless a bound is explicitly uniform in the mesh.

We use positive association (FKG), Holley's comparison and the Griffiths--Kelly--Sherman inequalities (GKS) \cite{FKG,Holley,GKS}. In particular spin monomial expectations increase under addition of nonnegative bonds or fields when the fields are nonnegative. Conditioning on the exterior of a spatial subinterval at all times bounds increasing interior observables above by those with a frozen plus exterior. These comparisons pass to the quantum limit.

Let $u_R(h)$ be the central mean of $Z$ in the plus interval $[-R,R]$ at uniform $h\ge0$. Conditioning gives $u_R(h)\downarrow M(h)$. The mean at any site of a plus interval lies above $M(h)$ by embedding in successively larger centered intervals. At depth greater than $R$ it lies below $u_R(h)$. Hence the derivatives of the plus partition logarithms per site converge to $M(h)$. Integration gives
\begin{equation}\label{eq:der}
                 p(h)-p(0)=\int_0^h M(s)\,ds,\qquad M(h)=p'(h+).
\end{equation}
Indeed $M$ is increasing in the weak sense and upper semicontinuous as the infimum of continuous functions, hence right continuous. The same infimum gives joint upper semicontinuity of $m=M(0)$ in $(J,g)$, and GKS gives monotonicity in $J$ at fixed $g$.

For $|x-y|>R$ and both sites at depth greater than $R$, conditioning outside the radius-$R$ box at $x$ and multiplying by the nonnegative exterior variable $1+\sigma_y$ gives, at $h=0$,
\begin{equation}\label{eq:pair}
 \av{Z_xZ_y}_{\fr}\le\av{Z_xZ_y}_{+}
 \le u_R(0)(1+\av{Z_y}_+)-\av{Z_x}_+
 \le u_R(0)(1+u_R(0))-m .
\end{equation}
The last bound tends to $m^2$. In particular no uniform clustering rate will be needed.

\subsection{Connectivity and a short time segment}
Use Edwards--Sokal coloring and the $q=2$ random-cluster (FK) representation \cite{ES,Grimmett}. An edge of coupling $a$ has parameter $p_e=1-e^{-2a}$. Given the other edges its opening probability is $p_e$ if the endpoints are joined and $p_e/(2-p_e)=\tanh a$ otherwise. Boundary identifications increase connectivity. Under free boundary conditions each component has an independent fair sign. Under plus conditions exterior vertices are wired with sign $+$, so the spin mean is the probability of a path to the exterior. Paths use only physical edges. Boundary identifications enter the law, never a path. An escape from a box stops at the first exit. One may first truncate the exterior. The probability of an omitted opening is at most twice the omitted coupling mass, and conditional on their closure the remaining graph has the truncated law.

For the upper comparison contract all vertical lines and dominate by independent edges of rates $2JK_r$, where rate $t$ denotes probability $1-e^{-t}$. When $4JS_K<1$, summing over simple paths bounds the expected cluster size by $\sum_{k\ge0}(4JS_K)^k$. The escape probability vanishes as the interval grows. Also the probability of closing all horizontal edges incident on one line gives $m\le1-e^{-4JS_K}<1$.

Suppose $C>0$. By Wang et al.\ \cite[Supplement, Secs.~III--VIII, in particular (S47) at $q=1$]{WLCY}, independent bonds of rates $b_0K_r$ percolate at some finite $b_0>0$. We show why positive transverse field preserves existence. Fix $0<\delta<1$, put $J=2b_0/\delta$ and use $\lceil\delta L\rceil$ consecutive slices starting at time zero. Independent lower edges are available with probabilities $1-e^{-JK_r/L}\le\tanh(JK_r/L)$ horizontally and $\tanh v_L=e^{-2g/L}$ vertically. Keep each site whose segment is intact, thinning independently to probability $p_0=e^{-2g\delta}$. Include artificial independent thinning for exterior endpoints. Between retained sites the accumulated horizontal rates can be reduced to $2b_0K_r$.

For completeness, adapt the posterior comparison of \cite[Supplement, Sec.~V.C]{WLCY}. Given any other site indicators and a history of effective edge observations excluding the edge under test, a site's conditional probability of presence is at least
\[
                 q_0=\frac{p_0 e^{-4b_0S_K}}{1-p_0+p_0e^{-4b_0S_K}}.
\]
An incident opening forces presence. Otherwise the likelihood ratio for the observed closures is at least $e^{-4b_0S_K}$. Averaging over unspecified indicators preserves this bound. Applying it successively at the two endpoints gives joint presence at least $q_0^2$. Choose $\delta$ so small that
$q_0^2\ge (1+e^{-b_0S_K})^{-1}$. Then the conditional effective opening probability at distance $r$ is at least $q_0^2(1-e^{-2b_0K_r})\ge1-e^{-b_0K_r}$. Sequential coupling proves domination in finite regions. A path of present sites lifts to the cylinder through the intact segments. Exhaust the exterior, take $L\to\infty$ at fixed interval and then enlarge the interval. The resulting $m$ is bounded below by the positive independent percolation probability at the origin.

\section{A logarithmic lower bound on the jump}\label{sec:gap}
Here we adapt the crossing recursion of Wang et al.\ \cite[Supplement, Sec.~X.C--I, (S74)--(S90)]{WLCY}, following Pei's observation about its integration range \cite[Sec.~1.2]{PeiGap}. Assume $m>0$ and $C<\infty$. Fix $m<\eta<1$. Choose $R$ large and then $L$ sufficiently large so that the wired escape probability $\rho_{R,L}$ from $(0,0)$ in $[-R,R)$ is below $\eta$ with a fixed margin. Half-open and closed centered intervals give the same limit by nesting. All intervals here are intersected with $\Z$.

In $I_s=[-3s,3s)$ let $u_L(s)$ be the wired probability of no crossing from the left exterior to the right exterior, with intermediate vertices in $I_s$ and spatial edge lengths at most $s$. Time steps have length zero. Put
\[
 T_s=\sum_{r>s}K_r,\qquad M(s,\lambda)=\sum_{s<r\le\lambda s}rK_r .
\]
For all real $s\ge s_0$ sufficiently large and $\lambda\ge36$ we claim
\begin{align}
 u_L(\lambda s)&\ge\frac{\lambda}{10e}
 e^{-44JsT_s-2J\eta^2 M(s,\lambda)}
 \min\{u_L(s),1/\lambda\},\label{eq:rec}\\
 u_L(s)&\ge \exp[-4J(6s+1)S_K].\label{eq:close}
\end{align}
The second estimate follows by closing all horizontal edges touching $I_s$. The essential point of the first is the factor $\eta^2$ multiplying the cost of long bonds that can carry a crossing. A large bond matters only if both its endpoints have routes out of their immediate surroundings.

Call an open horizontal edge $e$ of length $r>s>2R$ a bridge if, without $e$, each endpoint escapes its own translate of $[-R,R)$, including all time slices. When the two boxes lie in the volume, its probability is at most
\[
 (1-e^{-2JK_r/L})\left(\rho_{R,L}^2+8JR^2\sup_{d>s-2R}K_d\right).
\]
Indeed, first estimate the joint escape test ignoring $e$. The probability any edge between the boxes is open, including $e$, is bounded by the second term in parentheses by counting at most $4R^2L$ edges. Conditional on their closure the two tests can be exposed successively, each bounded by its wired maximum. Finally the test ignoring $e$ is measurable off $e$, giving the prefactor. Summability allows $s_0$ so large that the parentheses are at most $\eta^2$.

In $[-\lambda s,\lambda s)$ place candidates $z+I_s$ at multiples $z$ of $\lceil9s\rceil$ with $|z|+3s\le\lambda s$. Their number lies between $\lambda/10$ and $\lambda$. A candidate qualifies if no edge longer than $s$ is open touching its guard $z+[-5s,5s)$, and no bridge of length at most $\lambda s$ spans the candidate in one step. The relevant endpoint boxes for spanning edges lie inside $I_{\lambda s}$. These requirements are decreasing. The guard has at most $11s$ sites, and at most $r$ spatial pairs of length $r$ span a candidate. FKG and $1-\eta^2(1-e^{-t})\ge e^{-\eta^2t}$ therefore give the exponential in \eqref{eq:rec} as a lower bound on each qualification probability. The number of slices cancels the denominator $L$ in every exponent.

A large crossing crosses each qualifying candidate by short edges. To see this, erase loops in the full path, take its first visit to the right of the candidate and the last preceding visit to the left. A single intervening step would be a bridge because the two remaining path portions leave the endpoint boxes. Otherwise all intervening edges touch the guard. Work first with a finite exterior. Reveal all edges longer than $s$, then the short edges (including vertical ones) touching the boxes of endpoints of open long edges. This determines every bridge test needed for qualification, by stopping at first exit. No revealed short edge touches a qualifying candidate. Otherwise an open long edge would have an endpoint within $s+R<2s$ of that candidate, inside its guard.

Given the revealed data, inspect the $k$ qualifying candidates from left to right. Their short edge sets are disjoint. At each step, condition further on all edges not touching the next candidate. Its short edges are still uninspected, since the exposure rule depends only on the revealed data. The FK law there has induced boundary wiring and all touching long edges closed. Wiring the whole exterior and restoring the missing bonds bounds the crossing probability above by $1-u_L(s)$. Thus the conditional probability of crossing all $k$ is at most $(1-u_L(s))^k$. Exhaust the exterior as in Section~\ref{sec:cylinder}. Use
$1-(1-u)^k\ge(k/e)\min\{u,1/\lambda\}$ for $k\le\lambda$ and average $k$ to obtain \eqref{eq:rec}.

Take a diagonal subsequence $L\to\infty$ with $u_L(s)\to u(s)$ for every $s$ since the interval and cutoff pairs are countable. Then $q(s)=-\log u(s)$ is a nonnegative locally bounded step function. We need
\begin{equation}\label{eq:cap}
                      2q(s)+84JsT_s\longrightarrow\infty .
\end{equation}
In the wired interval $[-20s,20s)$ close all edges longer than $s$ touching $[-10s,10s)$ and prohibit short crossings of the two side blocks $\pm\lceil6s\rceil+I_s$. The probability is at least $e^{-84JsT_s}u_L(s)^2$ by FKG and wired comparison. These events prevent escape from $I_s$. On no escape, the conditional mean over FK colors of the time-zero mean $Y$ on $I_s$ is zero. Thus $m^2$ times the probability of no escape is bounded by $\E(Y-m)^2$. After the time limit the latter tends to zero. Indeed the plus one-point functions are at least $m$, and \eqref{eq:pair} controls all pairs save a fraction $O(R'/s)$ at any fixed separation cutoff $R'$, after which we let $R'\to\infty$. This proves \eqref{eq:cap}.

Write $a=\log\lambda$. Taking logarithms in \eqref{eq:rec} gives
\[
 q(\lambda s)-q(s)\le -a+\log(10e)+44JsT_s+2J\eta^2M(s,\lambda)+(a-q(s))_+.
\]
Integrate against $ds/s$ on $[s_0,X]$. The left side is bounded below by $-\int_{s_0}^{\lambda s_0}q(s)\,ds/s$. The two costs satisfy
\[
 \int_{s_0}^X sT_s\,\frac{ds}{s}=E(X)-E(s_0),\qquad
 \int_{s_0}^X M(s,\lambda)\,\frac{ds}{s}\le aE(\lambda X),
\]
by counting the range of each distance. Choose $X=N_j/\lambda$ where $E(N_j)/\log N_j\to C$. Both costs divided by $\log X$ are then bounded in upper limit by $C$ and $aC$, respectively. For any $D>0$, \eqref{eq:cap} implies eventually $(a-q(s))_+\le(a/D)sT_s$. Its normalized integral vanishes by letting $D$ grow. Thus
\[
                   0\le -a+\log(10e)+44JC+2J\eta^2aC .
\]
Let $a\to\infty$ and then $\eta\downarrow m$. This proves \eqref{eq:gap}, excluding order for $C=0$. At finite positive $C$, take ordered points down to the first onset and apply upper semicontinuity. Together with Section~\ref{sec:cylinder} this proves Theorem~\ref{thm:A}.

\section{Open boundaries and small deletions}\label{sec:surface}
For a general nonnegative summable interaction $A$ in the exponent, attach the subscript $A$ to $F,p,M$ when needed. The quantity
$d_A(n)=np_A(0)-F_{A,n}(0)$ is nonnegative, nondecreasing, and bounded by $W_n$. For monotonicity, add one endpoint to a free interval. The partition-log increment is $\log(2\cosh g)$ plus an integral of equal-time pairs as its bonds are switched on. These pairs increase on extending the opposite end by GKS. The increments therefore increase to the pressure by Cesàro averaging. The upper bound follows by tiling. This is the finite-cylinder version of \cite[Lemma S3.1]{BhJump}.

\begin{theorem}[Missing bonds at zero field]\label{thm:C}
If $\sum_r r A_r=\infty$ then, with $m=p_A'(0+)$,
\[
                     d_A(n)=m^2W_n+o(W_n).
\]
For fixed $t>0$ put $f_n(t)=F_{A,n}(t b)$ with the actual missing fields \eqref{eq:boundary}, and let $\rho_n(t)$ denote the corresponding Gibbs matrix of trace one. Along any sites receding from both ends,
\begin{equation}\label{eq:weak}
 \tr(\rho_n(t)Z_i)\longrightarrow m,\quad
 f_n(t)-f_n(0)=2tmW_n+o(W_n),\quad
 \Drel(\rho_n(t)\Vert\rho_n(0))=o(W_n),
\end{equation}
where $\Drel(\rho\Vert\tau)=\tr\rho(\log\rho-\log\tau)$.
\end{theorem}

For the critical classical inverse-square coefficient see Bhattacharya \cite[Proposition S1.2]{BhScale}. We continue the \emph{local} response along the actual exterior field profile, using the scaled-field idea of Bhattacharya \cite[Theorem S2.2]{BhJump} and Pei \cite[Lemma 3.2]{PeiHeavy}.

\subsection{A local half-plane estimate}\label{sec:analytic}
On a finite Trotter graph with separate fields $H_v$ write the partition function, after extracting $\exp(\sum_v H_v)$, as a multiaffine polynomial in $z_v=e^{-2H_v}$. The Lee--Yang nonvanishing property \cite{LY} holds for $|z_v|<1$ for every $v$. Here is a direct verification. Give each edge separate endpoint variables. Its polynomial up to a factor is $1+c(z+w)+zw$ with $c=e^{-2a}$ for coupling $a$, and
$|1+cz|^2-|c+z|^2=(1-c^2)(1-|z|^2)$. Multiply these polynomials. To identify two copies of a vertex, replace $A+Bz+Cw+Dzw$ by $A+Du$, retaining only equal spins. With all other variables inside the disk, $A\ne0$ and the zeros of $A+(B+C)z+Dz^2$ have modulus at least one, so $|D|\le|A|$. Repeated contraction and the factors $1+z$ for isolated vertices give the assertion.

Writing the resulting polynomial as $A+z_v C$ gives $|C/A|\le1$. The spin mean $(A-z_v C)/(A+z_v C)$ has positive real part. On any domain of a complex field parameter where all fields have positive real part, these local means form a normal family provided some common parameter value gives real means in $[0,1]$. Indeed their Cayley transforms $(a-1)/(a+1)$ are disk bounded and take values in $[-1,0]$ there. No limit is identically $+1$, so the maximum principle permits inversion. Fixed-volume real Trotter limits identify the analytic limits by the identity theorem. The same argument applies to subsequent volume limits wherever real convergence is known on an interval.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Every $b_i$ is positive by unbounded support and tends to zero uniformly with depth. For $t\ge1$ the local mean in \eqref{eq:weak} is at least $m$. For a centered subinterval of radius $R$ it is at most $u_R((t-1)\max_{|j-i|\le R}b_j)$, since the unit part of the missing field is already counted in the subinterval's plus condition. Let the depth increase and then $R\to\infty$. This gives convergence to $m$ for $t\ge1$. Apply Section~\ref{sec:analytic} with fields $t b_i/L$. Every subsequential analytic limit along receding sites equals $m$ on $t>1$, hence throughout $\Re t>0$. This proves the local assertion for every $t>0$.

A fixed edge strip has bounded $b$-mass whereas $2W_n\to\infty$. Thus $f_n'(t)/(2W_n)\to m$ for every $t>0$, with absolute value bounded by one for real $t$. Integrate from zero and use
$\Drel(\rho_n(t)\Vert\rho_n(0))=t f_n'(t)-f_n(t)+f_n(0)$.

In a length-$kn$ free interval let $P$ be the sum of cross-tile terms $A_{y-x}Z_xZ_y$, let $\omega$ be its full free Gibbs state, and put $\tau=\rho_n(1)^{\otimes k}$. The Gibbs variational principle, or nonnegativity of relative entropy in both directions, gives
\[
 \tau(P)-k\Drel(\rho_n(1)\Vert\rho_n(0))
 \le F_{kn}(0)-kF_n(0)\le\omega(P).
\]
Terms incident to the $R$-wide edge strips cost $O(kR\sum A_r)$. On the remaining pairs \eqref{eq:pair} gives an upper bound tending to $m^2$ for $\omega$, and factorization and the plus lower bound give at least $m^2$ under $\tau$. The total weight is $kW_n-W_{kn}$. Divide by $k$, send $k\to\infty$, divide by $W_n$, then send $n\to\infty$ and $R\to\infty$, in that order.
\end{proof}

\subsection{Deletion and the even correlations}\label{sec:delete}
\begin{lemma}\label{lem:delete}
If $0\le D\le A$ has mass $\ell=\sum D_r\downarrow0$ and $A'=A-D$, then
\begin{equation}\label{eq:del}
                 p_A(0)-p_{A'}(0)\ge (m^2-o(1))\ell .
\end{equation}
For each supported distance $d$ the bulk free and plus equal-time pair expectations at zero field agree. If the support generates $\Z$ they agree at every fixed distance.
\end{lemma}
\begin{proof}
By GKS and Holley's comparison,
$M_{A'}(h)\le M_A(h)\le M_{A'}(h+2\ell)$ for $h\ge0$. Indeed at each slice the missing conditional field is at most $2\ell/L$, including frozen exterior spins. Thus $M_{A'}(2\ell t)\to m$ for $t\ge1$. The local half-plane argument in Section~\ref{sec:analytic}, first at fixed volume and then in centered plus boxes, extends this to every $t>0$. Equation~\eqref{eq:der} and bounded convergence show that replacing zero by $2\ell$ in the pressure difference costs $o(\ell)$. Interpolating the deleted couplings in plus boxes at $2\ell$ gives a gain at least $\ell M_{A'}(2\ell)^2$ per site in the limit, by GKS, positive association and the nonnegative exterior terms. This proves \eqref{eq:del}, following \cite[Theorem S2.2]{BhJump} and \cite[Lemma 3.2]{PeiHeavy}.

Write $c_{\fr}(d),c_+(d)$ for the bulk pair limits. Free pairs increase under enlargement by GKS. For plus pairs use nesting of the increasing events that all spins of a given subset are positive, then expand the product in these indicators. Squeezing between smaller and larger boxes gives uniform convergence with depth for each fixed $d$, and translation invariance. By \eqref{eq:pair} and association $c_+(d)\to m^2$ as $d\to\infty$.

For $A_d>0$ delete just $\ell$ at $d$. In the preceding interpolation at $2\ell$, use the actual plus pair of $A'$ as the lower integrand. This law dominates the plus law of $A$ at zero. In an ordered coupling the pair expectation difference in absolute value is at most the sum of the two one-site differences, in the bulk $2(M_{A'}(2\ell)-m)=o(1)$. Thus at zero the pressure gain is at least $\ell(c_+(d)-o(1))$. Differentiation at the upper endpoint in free boxes bounds it above by $\ell c_{\fr}(d)$. GKS gives the reverse comparison of the pairs.

For general $d$ join $0$ to $d$ by a simple path of $k$ supported steps. Inspect the event that each path edge has an open copy in a window of $l=\lfloor\delta L\rfloor$ slices from time zero, $0<\delta<1$. Couple free and plus FK edges monotonically. The probability difference is at most the sum of the single-copy opening differences. On a step of strength $a$, each difference is
\[
 \tfrac12(1-e^{-2a/L})\big(\av{\sigma_x\sigma_y}_+-\av{\sigma_x\sigma_y}_{\fr}\big)
\]
by coloring. After summing over $l$ slices this vanishes in the successive time and bulk limits by the supported case.

Given the spins, divide the conditional event probability by $\prod_{\rm steps}(1-e^{-2al/L})$. The ratio is in $[0,1]$ by conditional independence and equals the indicator that all path spins agree at time zero if no path site flips in the window. The divisor has a positive limit at fixed $\delta$. In either law each adjacent time pair disagrees with probability at most $(1-e^{-2g/L})/2\le g/L$ by GKS. Thus the error in the normalized probability is at most $(k+1)g\delta$ in each law. For fixed $\delta$ take $L\to\infty$, then send the spatial ends away. The difference of agreement probabilities is bounded in absolute value by $2(k+1)g\delta$. Only now let $\delta\downarrow0$. The agreement indicator is $2^{-k}$ times the sum of all even monomials on the path vertices. Each plus-minus-free difference is nonnegative by GKS, so the endpoint difference vanishes too.
\end{proof}

At $g=0$ the even-correlation conclusion also follows from Raoufi's Gibbs-state theorem \cite{Raoufi}, as noted in \cite[Sec.~1]{PeiHeavy}. The time window above avoids a classification of states on the infinite cylinder.

\section{Free blocks and the cost of sign changes}\label{sec:records}
For the rest of the jump proof assume $J>0$, $m>0$, the support generates $\Z$ and $0<B\le C<\infty$. We work at the ordered point, without assuming any critical identity. The proof will show why the strict inequality $2JB m^2>1$ makes order stable under small changes of both parameters.

\subsection{Spatial means and time averages}
For a spatial interval $I$ let $X_I(t)=|I|^{-1}\sum_{i\in I}\sigma_i(t)$ and $\overline X_I=L^{-1}\sum_t X_I(t)$. In a finite free cylinder,
\begin{equation}\label{eq:time}
 \lim_{L\to\infty}\E\frac1L\sum_t |X_I(t)-X_I(0)|^2\le\frac{4g}{|I|}.
\end{equation}
Indeed with $Q=|I|^{-1}\sum_{i\in I}Z_i$ and $H=H_n(0)$, the two-time product at separation $\lfloor Lu\rfloor$ converges by the product formula on both segments to
$\Gamma(u)=\tr(e^{-(1-u)H}Qe^{-uH}Q)/\tr e^{-H}$. Spectral expansion gives convexity, symmetry about $1/2$, and
\[
 \Gamma'(0)=-\tfrac12\av{[Q,[H,Q]]}
           =-\frac{2g}{|I|^2}\sum_{i\in I}\av{X_i}.
\]
Here $X_i$ is the Pauli matrix of \eqref{eq:model}. Integrate $2(\Gamma(0)-\Gamma(u))$ by bounded convergence to get \eqref{eq:time}.

We adapt the field comparison of \cite[Lemma S3.3]{BhJump} to weighted sums on a single slice. The bound holds also at disordered points. For deterministic $0\le w_j\le1$ put $Y_t=\sum_j w_j\sigma_j(t)$. Given $\eta>0$, there is $s_0>0$ such that, uniformly in the free interval, the weights and $t$, for all sufficiently large $L$,
\[
                 \log\E e^{s_0Y_t}\le s_0(m+\eta)\sum_j w_j .
\]
Indeed, choose $R$ with $u_R(0)<m+\eta/2$. For all sufficiently large $L$ the same strict bound holds for the central mean in the plus cylinder of radius $R$. Add $s\sum_{j=-R}^R\sigma_j(t)$ to its exponent on that slice alone. The derivative of the central spin mean at $t$ is a sum of $2R+1$ covariances, each at most one. Thus $s_0=\eta/[2(2R+1)]$ keeps the mean below $m+\eta$ for $0\le s\le s_0$.

In the free interval tilted by $sY_t$, apply this comparison at each site $j$. If necessary first enlarge the interval by GKS to contain the radius-$R$ box about $j$, extending the weights by zero. Condition on the exterior of the box, impose its full plus boundary condition and raise the weights inside to one. This bounds the tilted mean of $\sigma_j(t)$ by $m+\eta$. Integrating the derivative of $\log\E e^{sY_t}$ proves the bound.

For $\epsilon>0$ take $w_j=\one_{\{j\in I\}}$ and $\eta=\epsilon/2$. Jensen's inequality gives the same exponential moment bound for $|I|\overline X_I$. By spin reversal and the exponential Markov inequality, for all sufficiently large $L$,
\begin{equation}\label{eq:ceiling}
 \Prob(|Y|>m+\epsilon)\le 2e^{-c_\epsilon |I|},
 \qquad Y=X_I(0)\ \text{or}\ \overline X_I,\quad c_\epsilon=s_0\epsilon/2 .
\end{equation}

In the time-zero free law after the time limit, linearly interpolate
$P_N(k/N)=N^{-1}\sum_{i=1}^k\sigma_i(0)$, $0\le k\le N$. These functions lie in the compact space of $1$-Lipschitz primitives starting at zero with the uniform norm. Applying the ceiling to rational intervals shows that every weak limit has derivative $mz$ almost everywhere with $|z|\le1$. We extend $z$ by zero off $[0,1]$.

\subsection{Averaging a layer of actual bonds}
The following estimate permits \emph{absolute} energy errors to be controlled before taking expectations. Uniformly over deterministic rows with $|w_i|\le D$ and all interval sums bounded in absolute value by $D$,
\begin{equation}\label{eq:row}
       \left\|N^{-1}\sum_{i=1}^N w_i\sigma_i(0)\right\|_{L^2}\ \longrightarrow\ 0 .
\end{equation}
Indeed, on any fixed length-$n$ block far from the ends the squared norm of its normalized sum is at most
\[
 \frac{m^2D^2}{n^2}+
 \frac{D^2}{n^2}\sum_{i,j=1}^n |c_{\fr}(|i-j|)-m^2|+o(1)
\]
with $c_{\fr}(0)=1$, where the error is uniformly small beyond a fixed strip depending on $n$. The first two terms vanish as $n\to\infty$ by Lemma~\ref{lem:delete} and $c_+(d)\to m^2$. Divide into $n$-blocks, discard the strips and incomplete blocks, and use the $L^2$ triangle inequality, sending $N\to\infty$ first.

\subsection{Records and variation}
By Theorem~\ref{thm:C}, $\liminf d_A(N)/\log N=\Delta:=JCm^2$. Rounding down to powers of two preserves this lower limit by monotonicity of $d_A$. For each $c>\Delta$ the sequence $d_A(2^k)-ck\log 2$ is unbounded below. Taking successively later running minima as $c\downarrow\Delta$ gives dyadic lengths $N\to\infty$, called records, with
\begin{equation}\label{eq:record}
 d_A(N)-d_A(2^{-j}N)\le(\Delta+o(1))j\log2,\qquad 0\le j\le\log_2 N .
\end{equation}
The error is uniform in integer $j$. We follow the record and energy arguments of \cite[Sec.~S3]{BhJump} and \cite[Proposition S1.2, Eq.~(S1.14)]{BhScale}, retaining the ratio of the two tail coefficients.

Fix $0<b<B$, the sequence \eqref{eq:disc}, and $V>0$. Delete the interaction
\[
 D_r=J q_r\int_0^{V/N} u e^{-ur}\,du
     =JN^{-2}q_r F_V(r/N),\qquad F_V(x)=\int_0^V v e^{-vx}\,dv .
\]
Since $\int_0^\infty u e^{-ur}du=r^{-2}$, this stays below $A$. Its mass is $JbV/N+O_{b,V}(N^{-2})$ by \eqref{eq:disc}, partial summation and $\int_0^{V/N}u/(e^u-1)\,du=V/N+O_V(N^{-2})$.

Let $G(n)=F_{A,n}(0)-F_{A-D,n}(0)\ge0$. Convexity, \eqref{eq:del}, \eqref{eq:record} and monotonicity of $d_{A-D}$ give, for fixed $j$,
\begin{align*}
 \sum_{i<k\le N}D_{k-i}\av{Z_iZ_k}_{\fr}
 &\ge G(N)\ge G(N)-G(2^{-j}N)\\
 &\ge (1-2^{-j})Jbm^2 V-\Delta j\log 2-o(1).
\end{align*}
Indeed $G(n)=n(p_A-p_{A-D})-d_A(n)+d_{A-D}(n)$ at zero field. In the first sum we may replace $q_{k-i}$ by $b$ at cost $o(1)$. For each $i$ use \eqref{eq:row} with $w_k=\one_{k>i}(q_{k-i}-b)F_V((k-i)/N)$ on $k>i$ and zero elsewhere. Partial summation gives the required common bounds. Multiply the normalized row sum by $\sigma_i(0)$ and average the absolute errors over $i$.

On a record subsequence with weak primitive limit $P$, the energy tends to
$Jbm^2\int_0^V\E\av{z,P_v z}\,dv$, where $\av{\cdot,\cdot}$ is the real $L^2(\R)$ product and $P_v$ convolves with $(v/2)e^{-v|x|}$. Indeed, symmetrization supplies $1/2$, and the diagonal and spreading each spin mass over its mesh cell cost $O_V(1/N)$ by boundedness and Lipschitz continuity of $F_V$. Uniform primitive convergence implies weak convergence of their derivative measures by integration by parts and bounded variation. Products against a continuous kernel then converge by uniform approximation by sums of separated functions. We have proved
\begin{equation}\label{eq:tv}
 \int_0^V D(v)\,dv\le 2^{-j}V+(C/b)j\log2,\qquad
 D(v)=1-\E\av{z,P_vz}\ge0 .
\end{equation}
Take $j=\lceil\log_2 V\rceil$ for $V\ge2$. Approximate-identity convergence gives $D(v)\to1-\E\norm{z}_2^2$, so $|z|=1$ almost everywhere inside, almost surely. The bound also supplies $v_k\to\infty$ with $\limsup v_kD(v_k)\le C/b$ by averaging against $dv/v$.

For each such zero-extended profile $f$ one has
$\TV(P_vf)\le 2v(1-\av{f,P_v f})$. Subtract $f(x)$ inside the derivative convolution, use $|f(x)-f(y)|\le |f(x)-f(y)|^2$ on $\{-1,0,1\}$ and expand the square. Lower semicontinuity under $L^1$ convergence and Fatou's lemma give $\E\TV(z)\le2C/b$. The records do not depend on $b$, so
\begin{equation}\label{eq:var}
           z=\pm1\ \text{a.e. on }(0,1),\qquad \E\TV(z)\le2C/B .
\end{equation}
A finite variation bound permits only finitely many sign changes, since each alternation between ordered Lebesgue points costs two. If $B=C$, the two exterior jumps already cost two. In this case every record limit is $P(x)=m\Sigma x$ for one fair sign $\Sigma$ by spin reversal, at every ordered coupling.

\section{Removing a layer across a cut}\label{sec:cut}
For $B<C$ the variation bound leaves room for interfaces. We now assume $2JB m^2>1$ and fix $b<B$ with $2Jbm^2>1$. Bhattacharya \cite[Sec.~S4]{BhJump} excluded interfaces by a Gaussian four-functions estimate. For independent percolation, Pei \cite[Proposition 5.1 and Remarks 7.2--7.3]{PeiCut} used the two windows and logarithmic integral below, with pointwise tail bounds and independence across the cut. Here we remove a layer of the actual bonds between the windows and use positive association of the remaining spins to compare the two choices of relative sign.

Fix a record limit law $\mu$ of $P_N$ and two windows
$I=[x-a,x-\delta]$, $H=[x+\delta,x+a]$ in $[0,1]$, where $0<\delta<a$. Between $NI$ and $NH$ alone delete the couplings $Jq_{j-i}/(j-i)^2$, using \eqref{eq:disc}.

At finite $N,L$ the term removed from the exponent is
\[
 W_{N,L}=\frac{J}{L}\sum_t\sum_{i\in NI,\ j\in NH}
                   \frac{q_{j-i}}{(j-i)^2}\sigma_i(t)\sigma_j(t).
\]
We intersect with the sites $1,\ldots,N$ throughout. This variable is bounded independently of $N,L$ at fixed $\delta,a$. In the original free law,
\begin{equation}\label{eq:tilt}
 \lim_{N\to\infty}\limsup_{L\to\infty}\E |W_{N,L}-W(P_{N,L})|=0,\qquad
 W(P)=Jb\int_I\int_H\frac{dP(u)\,dP(v)}{(v-u)^2}.
\end{equation}
Here $P_{N,L}$ is the interpolated primitive on slice zero of the finite mesh. At fixed $N$ its law tends to that of $P_N$. First replace $q_{j-i}$ by $b$ at each slice. For fixed $i$ the rows $\one_{j\in NH}(q_{j-i}-b)N^2/(j-i)^2$ on $NH$ and zero elsewhere meet \eqref{eq:row} by partial summation and separation. Time invariance gives the same estimate on every slice, and averaging over $i$ and $t$ bounds the absolute error in $L^1$. Next approximate the remaining smooth kernel uniformly on $I\times H$ by rectangular step functions. On each rectangle, \eqref{eq:time} and Cauchy--Schwarz permit both interval averages to be evaluated at time zero with vanishing time-averaged absolute error. Rounding and cell spreading have vanishing cost. Sending the uniform approximation error to zero proves \eqref{eq:tilt}. The same approximation by increments proves continuity of $W$ on the primitive space.

The law after deletion therefore has the limit
\begin{equation}\label{eq:law}
                  \nu(dP)=\frac{e^{-W(P)}\mu(dP)}{\int e^{-W}\,d\mu}.
\end{equation}
Indeed the finite-mesh density is proportional to $e^{-W_{N,L}}$. For fixed windows, replacing $W_{N,L}$ by $W(P_{N,L})$ in both numerator and denominator costs at most a constant times the mean error in \eqref{eq:tilt} for any bounded continuous test. The denominator stays bounded away from zero. Take $L\to\infty$ at fixed $N$ in the original and deleted laws, then let $N$ grow on the chosen subsequence. Continuity of $W$ gives \eqref{eq:law}. The limit $\nu$ is equivalent to $\mu$. The deleted interactions leave all couplings nonnegative, so $\nu$ is spin-flip symmetric and satisfies FKG for increasing functions of finitely many interval increments. This follows first for continuous bounded functions, since fractional endpoint coefficients are nonnegative, then for threshold events by continuous monotone ramps including the threshold atom.

\begin{figure}[tb]
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\fill[grid!27] (5,-.12) rectangle (6.3,3.18);
\draw[grid,thin,densely dashed] (5.65,-.12)--(5.65,3.37);
\draw[ink,->] (1.78,3.18)--(9.52,3.18);
\foreach \x/\tx in {2.15/{x-a},5/{x-\delta},5.65/{x},6.3/{x+\delta},9.15/{x+a}}{
 \draw[ink] (\x,3.11)--(\x,3.25);
 \node[ink,anchor=south,inner sep=1pt] at (\x,3.30) {$\tx$};
}
\draw[sea,line width=1.4pt] (2.15,3.18)--(5,3.18);
\draw[sea,line width=1.4pt] (6.3,3.18)--(9.15,3.18);
\node[sea] at (3.575,2.92) {$I$};
\node[sea] at (7.725,2.92) {$H$};
\node[ink,font=\footnotesize\sffamily\bfseries] at (11.82,3.38) {Removed exponent};
\foreach \y/\lab in {2.02/Opposite,.51/Aligned}{
 \draw[grid] (1.78,\y)--(9.52,\y);
 \node[ink,anchor=east,font=\footnotesize\sffamily\bfseries] at (1.61,\y) {\lab};
 \draw[sea,very thick] (2.15,\y+.4)--(5,\y+.4);
 \node[sea,anchor=south,inner sep=1.8pt] at (2.54,\y+.4) {$+m$};
}
\draw[rust,very thick] (6.3,1.62)--(9.15,1.62);
\node[rust,anchor=north,inner sep=1.8pt] at (8.76,1.62) {$-m$};
\draw[sea,very thick] (6.3,.91)--(9.15,.91);
\node[sea,anchor=south,inner sep=1.8pt] at (8.76,.91) {$+m$};
\node[rust] at (11.82,2.02) {$-Jbm^2 T$};
\node[sea] at (11.82,.51) {$+Jbm^2 T$};
\draw[<->,ink] (5,.05)--(6.3,.05) node[midway,above,inner sep=2.5pt] {$2\delta$};
\end{tikzpicture}
 \caption{Testing a putative jump between two pure windows. The horizontal axis is position on the unit interval. For a cut at $x$, the removed weight has the same magnitude $Jbm^2T$ on both profiles, with opposite signs. In the law with those bonds removed, association favors alignment. Restoring them costs an additional factor $e^{-2Jbm^2T}$ for opposite signs. The gray strip allows the cut to miss the jump by up to $\delta$.}\label{fig:cut}
\end{figure}

Let $L_+$ mean that $P'=m$ almost everywhere on $I$, and $R_\pm$ that $P'=\pm m$ almost everywhere on $H$. These are extremal increment events on the common support by \eqref{eq:var}. In particular $L_+$ is the increasing event $P(x-\delta)-P(x-a)\ge m|I|$. Hence
\[
 \nu(L_+\cap R_-)\le\nu(L_+)\nu(R_-)=\nu(L_+)\nu(R_+)
 \le \nu(L_+\cap R_+).
\]
On opposite and aligned windows respectively, $W$ equals $-Jbm^2T$ and $+Jbm^2T$, where
\[
 T=\int_\delta^a\int_\delta^a\frac{ds\,dt}{(s+t)^2}
  =\log\frac{(a+\delta)^2}{4a\delta}.
\]
Undoing \eqref{eq:law} and adding the spin-reversed inequality gives
\begin{equation}\label{eq:opposite}
 \mu(\text{opposite pure windows})\le e^{-2Jbm^2T}
                              \le (4\delta/a)^{2Jbm^2},
\end{equation}
since the two aligned events are disjoint. See Figure~\ref{fig:cut}.

If an interior jump has plateaus of length at least $2a$ on both sides, some point of a mesh of spacing $\delta$ lies within $\delta$ of it and tests opposite pure windows. Summing \eqref{eq:opposite} over at most $2+1/\delta$ cuts and sending $\delta\downarrow0$ excludes it because $2Jbm^2>1$. No estimate in \eqref{eq:tilt} uniform in $\delta$ was needed. Take a countable sequence $a\downarrow0$ and use finiteness of the number of jumps. Every record limit is thus
\begin{equation}\label{eq:plateau}
                  P(x)=m\Sigma x,\qquad \Prob(\Sigma=\pm1)=1/2
\end{equation}
with a single sign for all intervals. In particular the time-zero averages over any fixed finite list of subintervals of positive relative lengths converge jointly to this same signed mean.

\section{One component on common time slices}\label{sec:fourier}
The next step turns \eqref{eq:plateau} into a statement about actual sites occupied by a component. A bound on its total size could still allow all the mass in a cell to lie on the wrong parity. We control an entire finite Fourier transform on each cell to handle every displacement at once.

Fix a finite list $\calF$ of proportional intervals $F$ in a record block of length $N$, each of length $h=|F|\ge\kappa N$ with $\kappa>0$. In each cell number the sites locally from $1$ to $h$. Choose a component $C_*$ of the free FK cylinder having largest mass on slice zero, breaking ties deterministically.

\begin{lemma}\label{lem:fourier}
Assume \eqref{eq:plateau} on the records. For each $\zeta,\epsilon>0$, with probability tending to one in the order $\lim_{N\to\infty}\liminf_{L\to\infty}$ along those records, at least $(1-\epsilon)L$ common slices $t$ satisfy, for every $F\in\calF$,
\begin{equation}\label{eq:fft}
 \max_{0\le k<4h}
 \left|\sum_{j=1}^h(\one_{\{(j,t)\in C_*\}}-m)e^{2\pi\mathrm i k j/(4h)}\right|
 \le\zeta h .
\end{equation}
\end{lemma}
\begin{proof}
First obtain a lower mass bound using the coloring argument of \cite[Proposition S5.5, Eqs.~(S5.22)--(S5.24)]{BhJump}. Let $X$ be the slice-zero mean of the whole block. Equations~\eqref{eq:time} and \eqref{eq:plateau} give
\[
 U=\E(X^2-m^2)^2\to0,\qquad
 V=\sum_{F\in\calF}\E L^{-1}\sum_t(X_F(t)-X)^2\to0 .
\]
Given the graph, let $a_i$ be component $i$'s fraction on slice zero and $b_{i,F,t}$ its fraction on $F$ at $t$. With $A_0=\sum_i a_i^2$ and $x=\max_i a_i^2$, the conditional errors after averaging colors are
\[
 (A_0-m^2)^2+2(A_0^2-\textstyle\sum_i a_i^4),\qquad
 \sum_F L^{-1}\sum_t\sum_i(b_{i,F,t}-a_i)^2 .
\]
The first is at least $(A_0-m^2)^2+2(A_0-x)^2\ge\frac23(m^2-x)^2$. For $0<\xi<\min(m,1-m)$, with high probability $C_*$ thus has slice-zero fraction above $m-\xi/2$. If it has fraction below $m-\xi$ in any listed cell on more than $\epsilon L/2$ slices, the second error on this event is at least $\epsilon\xi^2/8$. Markov's inequality gives a common lower mass bound outside those exceptional slices.

For the upper bound fix a slice $t$ and deterministic weights $0\le w_j\le1$ supported on one listed cell of length $h$. Let $d_i$ be the sum of these weights on component $i$ at $t$. Given the free FK graph, independent signs give
\[
 \E\big[e^{s_0Y_t}\mid\text{graph}\big]
       =\prod_i\cosh(s_0d_i)\ge\tfrac12\exp\big(s_0\max_i d_i\big).
\]
Apply the moment bound preceding \eqref{eq:ceiling} with $\eta=\xi/2$. Since $\sum_j w_j\le h$, for all sufficiently large $L$,
\begin{equation}\label{eq:weighted}
 \Prob\left(\max_i d_i>m\sum_j w_j+\xi h\right)
       \le 2e^{-s_0\xi h/2}.
\end{equation}
This controls even the component chosen from slice zero.

At every frequency in \eqref{eq:fft} test $(1\pm\cos)/2$ and $(1\pm\sin)/2$ on the cell. Summing \eqref{eq:weighted} over the $O(N)$ tests bounds the expected fraction of failing slices by $O(N e^{-s_0\xi\kappa N/2})$. By Markov's inequality this fraction is at most $\epsilon/2$ with high probability. On the common slices where the lower mass bound also holds, each real and imaginary discrepancy is at most $3\xi h$ in magnitude. Take $5\xi\le\zeta$.
\end{proof}

\subsection{All displacements from the same event}
Take two cells of equal length $h$ on a common good slice in different blocks. Write $u_i,v_j$ for the indicators of their respective components, and $R$ for the displacement between their left ends, so $R+j-i>0$ throughout. Fix $0<\theta<m$. For $\zeta$ small enough and then $h$ large enough,
\begin{equation}\label{eq:allshifts}
                   \sum_{i,j}q_{R+j-i}u_i v_j\ge b\theta^2 h^2
\end{equation}
uniformly in $R$. Indeed $\sum_{i,j}q_{R+j-i}=bh^2+O(h)$ by \eqref{eq:disc}. Expand
$u_i v_j=m^2+(u_i-m)v_j+m(v_j-m)$. On the cyclic group of size $4h$ pad the cells by zeros and place $q_{R+k}$ at differences $-h+1\le k\le h-1$, zero elsewhere. Fourier inversion and Cauchy--Schwarz bound the term with $u-m$ in absolute value by
\[
        \max_k|\widehat{u-m}(k)|\,\norm{v}_2\,\norm{q_{\rm window}}_2
                       \le\sqrt2\,\zeta M h^2 .
\]
Here $u-m$ is padded after centering, the transform is unnormalized, and Parseval cancels the factor $1/(4h)$ from inversion. The remaining error has the same bound with the other factor constant on its cell. Choose $2\sqrt2\zeta M<b(m^2-\theta^2)$ and $\zeta<m-\theta$. The zero frequency also guarantees fraction at least $\theta$. For pairs whose distances are at most $D_{\max}$, \eqref{eq:allshifts} thus gives at least $b\theta^2h^2/D_{\max}^2$ in total $K$-weight across the occupied sites. No further probability estimate over shifts is required.

\section{Transfer to a smaller coupling}\label{sec:transfer}
Suppose $2JB m^2>1$. Keep $b$ as in Section~\ref{sec:cut}. Choose $0<\theta<m$, $0<\epsilon<1/4$, a power of two $H_0$ and $a>1/2$ with
\begin{equation}\label{eq:slack}
                \frac{(1-2\epsilon)Jb\theta^2}{(1+1/(2H_0))^2}>a.
\end{equation}
These choices are possible by strictness. We will prove order throughout a neighborhood of $(J,g)$ relative to the parameter quadrant.

\subsection{A classical comparison}
Let $D_d=a/d^2$ for $d\ge2$, choose $1/(2a)<r_0<1$, and choose $D_1$ sufficiently large for the classical Ising chain with couplings $r_0D$ to order. This uses Duminil-Copin, Garban and Tassion \cite[Sec.~3.1, Theorem 4(i)]{DGT} with $q=2$, $\beta=2r_0a>1$ and $\lambda=2r_0D_1$. Their infinite wired connectivity gives a lower bound on finite wired escape by restriction to the first exit and boundary domination. Coloring then gives positive magnetization. For this classical chain its two coefficients coincide. By \eqref{eq:var} alone its free second moments $\av{(M_0^{-1}\sum_{i=1}^{M_0}S_i)^2}_{r_0D}$ are bounded below by some $c>0$ along unbounded lengths $M_0$. This uses no critical equality.

For independent Bernoulli variables $\lambda_i$ of parameter $p_0$ on the classical sites the normalized finite free comparison of Bhattacharya \cite[Lemma S5.3]{BhJump} gives, for some $p_*<1$,
\begin{equation}\label{eq:dil}
 \E_\lambda\av{S_iS_j}_{\lambda_k\lambda_l D_{|k-l|}}
       \ge\av{S_iS_j}_{r_0D},\qquad i\ne j,\quad p_0\ge p_* .
\end{equation}
Indeed allow real site factors $s_i\in[0,1]$. As a function $f$ of one factor $s_k$, the expectation of $Y=S_iS_j$ has $f'=\Cov(Y,X)\ge0$ with $X=S_k\sum_{l\ne k}D_{|k-l|}s_l S_l$. Both $X$ and $X^2$ have nonnegative monomial coefficients, so GKS gives $f''=\Cov(Y,X^2)-2\av X f'\ge-Gf'$ with $G=4\sum_d D_d$. For $\eta(t)=-G^{-1}\log(1-(1-e^{-G})t)$, one has $\eta''=G(\eta')^2$ and $f\circ\eta$ is convex. As $\eta$ fixes zero and one, coordinatewise Jensen gives the uniform coupling $\eta(p_0)^2D$. Choose $p_*<1$ with $\eta(p_*)^2\ge r_0$.

\subsection{Fixing one block before varying the parameters}
Choose an integer $q$ so large that $q(1-2\epsilon)Jb\theta^2/16>D_1$. In a dyadic record block of length $N$ list its $H_0$ equal consecutive subcells, and also
\[
 E_j=(\ell_j/2,\ell_j]\cap\Z,\quad E_j^*=N+1-E_j,\quad
 \ell_j=N2^{-j},\qquad 0\le j<q .
\]
These are the facing layers of \cite[Sec.~S5.1]{BhJump}. Choose $\zeta$ as in \eqref{eq:allshifts}. Call the block good when one internal component satisfies \eqref{eq:fft} on all listed intervals on at least $(1-\epsilon)L$ common slices. By \eqref{eq:plateau} and Lemma~\ref{lem:fourier} choose one $N$ divisible by $2^q$ and $H_0$, so large that \eqref{eq:allshifts} applies to all lengths and the free probability of goodness exceeds $p_*$ with a fixed margin for all sufficiently large $L$.

Keep the event fixed, including the \emph{original} value of $m$. Its probability remains above $p_*$ in one neighborhood of $(J,g)$ for all those $L$. To see this, differentiate the finite FK law. For a parameter $s$ the derivative is the covariance of the event indicator with $\sum_e p'_e(s)\one_{\{e\ {\rm open}\}}/[p_e(1-p_e)]$, ignoring deterministic edges. For $J$ the coefficients on horizontal edges with $K_r>0$ are $(2K_r/L)/p_e$. Using $\Prob(e\text{ open})\le p_e$ bounds the absolute derivative by $2NS_K$. For $g$ use closed indicators, reversing the coefficient sign. The vertical $p_e=1-\tanh(g/L)$ has $|p'_e|\le1/L$ and closure probability at most $2(1-p_e)$. Hence the derivative is bounded by $2N/p_e$ uniformly on bounded $g$ ranges for $L\ge3$. The finite law extends continuously to $g=0$. Shrink the neighborhood to retain both strict coupling inequalities at $(J',g')$.

\subsection{Comparing fixed vertices before selecting components}
Partition a free $M_0N$-site cylinder into $M_0$ blocks. Given the internal edges, the conditional connectivity of two \emph{fixed} vertices is increasing in those edges, since extra wiring increases the remaining FK law. The true internal marginal dominates the product of independent free block laws by turning off all interblock couplings. Consequently we may lower bound each fixed pair probability by averaging its conditional connectivity under that product, as in \cite[Lemma S5.2]{BhJump}. Only now choose one qualifying component per good block by a deterministic rule. Delete interblock edges except those joining chosen components, and contract each selected component. This decreases connectivity or leaves it unchanged. Parallel couplings add. The selection rule itself requires no monotonicity.

For two good blocks the common slices overlap on at least $(1-2\epsilon)L$ times. At block distance $d\ge2$ the subcells with indices $r,s\in\{1,\ldots,H_0\}$ have distances at most $N(d+(s-r+1)/H_0)$.

Sum \eqref{eq:allshifts} over the common slices and use convexity of $x^{-2}$. The total effective coupling is at least
\[
 \frac{(1-2\epsilon)J'b\theta^2}{H_0^2}
 \sum_{r,s}\frac{1}{(d+(s-r+1)/H_0)^2}
 \ \ge\ \frac{(1-2\epsilon)J'b\theta^2}{(d+1/H_0)^2}\ \ge\ \frac a{d^2}.
\]
At distance one use $E_j^*$ facing $E_j$. Each has size $\ell_j/2$ and distances at most $2\ell_j$. Their disjoint pair sets each supply at least $(1-2\epsilon)J'b\theta^2/16$, enough in total for $D_1$.

Under the product law goodness indicators are independent of one another with common parameter above $p_*$. Each selected component occupies at least $\theta(1-\epsilon)$ of its block's space-time vertices. Sum the fixed-vertex inequalities over pairs of vertices in distinct blocks and use \eqref{eq:dil}. The diluted correlation already vanishes for distinct sites if either is absent. Thus the free mean $\overline X$ over the entire cylinder satisfies
\[
 \E_{J',g'}\overline X^2
 \ \ge\ \theta^2(1-\epsilon)^2
 \left[\left\langle\left(M_0^{-1}\sum_{i=1}^{M_0} S_i\right)^2\right\rangle_{r_0D}
              -\frac{1}{M_0}\right].
\]
Take $L\to\infty$ at fixed $M_0$ and then $M_0\to\infty$ along the classical lengths. Boundedness and \eqref{eq:ceiling} give $m(J',g')^2\ge\theta^2(1-\epsilon)^2c>0$.

\begin{proof}[Conclusion of Theorem~\ref{thm:B}]
At fixed $g$, strict surplus $2\Jc B\mc^2>1$ would give order at a smaller coupling. On a continuous path with a nonempty ordered set, its infimum $J_\star$ is positive by the small-coupling bound in Section~\ref{sec:cylinder}. Apply \eqref{eq:gap} along ordered points approaching $J_\star$ and use joint upper semicontinuity to obtain $2J_\star C m_\star^2\ge1$. Strict surplus would again give order at a smaller point on the path by the open neighborhood just proved. This gives both bounds and equality when $B=C$.
\end{proof}

When $B<C$ this argument does not identify the exact jump or establish attainability of both endpoints. Purely dyadic support can have $B=0$. The lower bound still applies when $C<\infty$, but it gives no upper estimate in terms of such a $B$.

\section{The next open-boundary term at nonzero field}\label{sec:next}
The proof of Theorem~\ref{thm:C} only needed an error small relative to the total missing interaction. We now fix $h\ne0$ and ask what remains after that leading term is removed. We use $A$ for the full summable interaction in the exponent, $b$ and $W_n$ as in \eqref{eq:boundary}, and in this section write
\[
        m=p'(h),\qquad \chi=p''(h),\qquad S_n=\sum_{i=1}^n b_i^2.
\]
Let $c(r)$ be the bulk equal-time covariance at distance $r$ in field $h$, and define the covariance cost of the missing bonds by
\[
                  E_n^{\rm cov}=\sum_{r\ge1}\min(n,r)A_r c(r).
\]

\begin{theorem}[Boundary response]\label{thm:D}
At fixed $h\ne0$ the derivatives above exist, $0<\chi<\infty$, and $c$ exists and is summable. If $S_n\to\infty$ and $E_n^{\rm cov}=o(S_n)$ then
\begin{equation}\label{eq:next}
 F_n(h)=np(h)-m^2 W_n+\tfrac12m^2\chi S_n+o(S_n).
\end{equation}
If $S_n$ and $E_n^{\rm cov}$ are bounded, then $F_n(h)=np(h)-m^2W_n+O(1)$. In particular $\sup_r rA_r<\infty$ suffices for bounded covariance cost. When $S_n\to\infty$, the bound $\sup_r\min(n,r)A_r=O(S_n)$ suffices for $E_n^{\rm cov}=o(S_n)$.
\end{theorem}

For example, if $A_r\asymp r^{-1-\alpha}$ with $\alpha>0$, then $E_n^{\rm cov}=O(1)$ and
$b_i\asymp i^{-\alpha}+(n+1-i)^{-\alpha}$ by summing the two tails. Thus $S_n\asymp\sum_{i=1}^n i^{-2\alpha}$. The correction in \eqref{eq:next} has order $n^{1-2\alpha}$ for $\alpha<1/2$ and $\log n$ for $\alpha=1/2$. For $\alpha>1/2$ the remainder after the leading deficit is bounded. In particular, for $A_r=Ja/r^2$ we obtain $F_n(h)=np(h)-Ja m^2\log n+O(1)$.

The susceptibility here is the static response in the absorbed field. In the transverse model the equal-time variance can differ from it. The two quantities enter different steps below. There is no uniform assertion as $h\to0$. By spin reversal it suffices to take $h>0$.

\subsection{Two response matrices}
For real site fields $u$ let $a_i(u)=\partial_i F_n(u)=\av{Z_i}$, $\calH(u)=\nabla^2 F_n(u)$ and $\mathcal C_{ij}(u)=\av{Z_iZ_j}-a_i a_j$. Both matrices have nonnegative entries by FKG on the Trotter graph, using time averages for $\calH$. For $u_i\ge h_0>0$, Section~\ref{sec:analytic} makes $a_i(u+z\one)$ a holomorphic function of nonnegative real part on $\Re z>-h_0$. The half-plane Schwarz--Pick estimate gives
\begin{equation}\label{eq:rows}
              0\le\sum_j\calH_{ij}(u)\le a_i(u)/h_0\le1/h_0 .
\end{equation}
Thus $\norm{\calH}_{2\to2}\le1/h_0$ by symmetry. The same normal-family argument applies on $|z|<h_0$ for shifts with coefficients in $[0,1]$.

In quadratic form,
\begin{equation}\label{eq:cov}
       0\le\mathcal C\le\calH+(g/3)\,\mathrm{Id}.
\end{equation}
For real $x$, put $O=\sum_i x_i(Z_i-a_i)$, with scalars multiplying the identity, and $\rho=e^{-H}/\tr e^{-H}$. Differentiating the exponential gives $x^\top\calH x=\int_0^1\tr(\rho^s O\rho^{1-s}O)\,ds$. For an unordered energy pair with half-gap $t$, the coefficients of the ordinary variance and $\av{[O,[H,O]]}$ relative to this integrated coefficient are $t\coth t$ and $4t^2$, respectively. Indeed for Gibbs weights $p_i,p_j$ the three coefficients are $p_i+p_j$, $2(p_i-p_j)\log(p_i/p_j)$ and $2(p_i-p_j)/\log(p_i/p_j)$, using continuity at coincidence. Diagonal terms agree in the two variances. The scalar bound $t\coth t\le1+t^2/3$ follows by differentiating $(3+t^2)\sinh t-3t\cosh t$. Since $[O,[H,O]]=4g\sum_i x_i^2 X_i$, this proves \eqref{eq:cov}.

The free central mean increases under enlargement by GKS and the plus mean decreases. Both bulk limits are analytic for positive $h$ by Section~\ref{sec:analytic}. Deep-site squeezing, integration and equality of pressures identify both with $p'(h)$. The single-site free comparison gives $m>0$. To see strict response, condition on all other spatial lines. Each of the two constant paths on one line has probability at least
\[
                    c_0=\frac{\exp[-2(h+2\sum_r A_r)]}{2\cosh g}.
\]
Indeed before the field tilt its probability is $\cosh(g/L)^L/(2\cosh g)$, and the tilt exponent has absolute value at most $h+2\sum A_r$. The time-average spin thus has conditional variance at least $4c_0^2$. The field derivatives converge at fixed volume by the finite-dimensional product formula, locally uniform in complex fields, or by Section~\ref{sec:analytic}. Hence $\calH_{ii}\ge4c_0^2$ at the uniform field and $m\le1-2c_0$. Taking the bulk limit of the common-shift derivative gives $\chi\ge4c_0^2$ by nonnegativity.

At fixed distance the bulk free pair has a limit by GKS and nesting, hence so does the covariance. Test \eqref{eq:cov} on indicators of intervals of length $k$ deep in a larger interval and divide by $k$. After bulk passage this yields
$\sum_{|r|<k}(1-|r|/k)c(|r|)\le1/h+g/3$. Nonnegativity gives summability. Consequently the first sufficient condition on $A$ in Theorem~\ref{thm:D} is immediate, and the second follows by dominated convergence against $c(r)$ after scaling by~$S_n$.

\subsection{Localization of the susceptibility}
For fixed $0\le t\le1$ the means at $h\one+t b$ converge to $m$ along every sequence of receding sites, being trapped between the free and plus means at $h$. The same squeeze holds for small real uniform shifts. Analytic convergence gives convergence of the row sums of $\calH(h\one+t b)$ to $\chi$.

No row mass escapes to large distances. To see this, take sites $i$ of increasing depth and radii $R\to\infty$. Shift only fields at $|j-i|>R$ by $z$, $|z|<h/2$. For either sign of real $z$ the central mean lies between the free and plus expectations at constant $h$ on the centered interval of radius $\min(R,i-1,n-i)$. The lower bound follows from GKS by deleting exterior interactions and excess fields. For the upper bound the excess $t b$ plus the largest possible contribution from the rest of the full interval is at most the subinterval's full plus field. Both bounds tend to $m$. Analytic convergence forces the derivative at zero, the row sum outside radius~$R$, to vanish in the limit.

For $S_n\to\infty$, it follows that
\begin{equation}\label{eq:quadratic}
                      b^\top\calH(h\one+t b)b=\chi S_n+o(S_n).
\end{equation}
Indeed the row-sum approximation $\sum_i b_i^2\sum_j\calH_{ij}$ has that asymptotic since fixed strips have bounded mass. Its excess over the left side is $\frac12\sum_{i,j}\calH_{ij}(b_i-b_j)^2$. For each fixed offset the sum of squared differences is bounded independently of $n$, since $b_i=\sum_{r\ge i}A_r+\sum_{r\ge n+1-i}A_r$ has bounded supremum and total variation. For large offsets apply $(b_i-b_j)^2\le2(b_i^2+b_j^2)$ and symmetry. Given any error tolerance, the preceding sequential row estimate supplies a fixed radius beyond which all row tails at greater depth are below tolerance. The excluded strip costs $O(1)$ by \eqref{eq:rows}. This proves \eqref{eq:quadratic}.

\subsection{A product state with the mean exterior field}
Put $F_*=F_n(h\one+m b)$, $a_*=a(h\one+m b)$ and $\delta=a_*-m\one$. Both $m$ and $a_{*,i}$ lie between $a_i(h\one)$ and $a_i(h\one+b)$. Integrating \eqref{eq:rows} in operator norm gives
\begin{equation}\label{eq:delta}
              \norm{\delta}_2\le\sqrt{S_n}/h,\qquad
              \sum_i b_i\delta_i^2=o(S_n)
\end{equation}
when $S_n\to\infty$. For the second bound exclude a fixed edge strip and use uniform smallness of $b_i$ in the remainder. For bounded $S_n$ use $O(1)$.

Let $\omega$ be the length-$kn$ free Gibbs state at $h$ and $\tau$ the product of $k$ length-$n$ states at $h\one+m b$. The full exponent minus the product exponent is
\begin{equation}\label{eq:cross}
 P=\sum_{\rm cross}A_{j-i}(Z_i-m)(Z_j-m)
       -m^2(kW_n-W_{kn})-m\sum_{i=1}^{kn} b_i^{(kn)} Z_i .
\end{equation}
This follows by subtracting the missing exterior of the \emph{whole} interval from each tile's exterior. The last term divided by $k$ vanishes in norm at fixed $n$. Factorization under $\tau$ and $2|xy|\le x^2+y^2$ give
\[
 \left|\tau\left(\sum_{\rm cross} A_{j-i}(Z_i-m)(Z_j-m)\right)\right|
 \le \sum_{\rm cross} A_{j-i}|\delta_i\delta_j|
 \le \frac{k}{2}\sum_{i=1}^n b_i\delta_i^2 ,
\]
where $\delta$ is repeated on each tile.

Under $\omega$ the products of deviations of the means from $m$ contribute $o(k)$ at fixed $n$ by bulk convergence and bounded incident strength. The equal-time covariance contribution per tile tends exactly to $E_n^{\rm cov}$. At each fixed displacement $r$ the number per tile is $(kn-r)_+/k-(n-r)_+\to\min(n,r)$. The fixed end strips affect only a vanishing fraction of pairs, and the bulk covariance is $c(r)$. Domination by $nA_r$ permits summation. With $\Delta_k=F_{kn}(h)-kF_*$ the Gibbs identities are
\[
        \tau(P)\le\Delta_k\le\omega(P),\qquad
             \Drel(\omega\Vert\tau)=\omega(P)-\Delta_k .
\]
By \eqref{eq:delta}--\eqref{eq:cross}, taking $k\to\infty$ first and using the assumed covariance bound yields
\begin{equation}\label{eq:match}
 F_*=np(h)+m^2W_n+o(S_n),\qquad
 \limsup_{k\to\infty} k^{-1}\Drel(\omega\Vert\tau)=o(S_n).
\end{equation}
Both errors are $O(1)$ in the bounded case.

Let $Q_b$ be $\sum_i b_i Z_i$ repeated on each tile. At fixed $n$, $\omega(Q_b)/k\to 2m W_n$. The variational inequality applied to $\log\tr\exp(\log\tau+\lambda Q_b)$ and \eqref{eq:rows} give
\[
 \lambda\big[\omega(Q_b)/k-b\cdot a_*\big]
      \le k^{-1}\Drel(\omega\Vert\tau)+\lambda^2 S_n/h
\]
for $|\lambda|$ small enough that all fields stay above $h/2$. Send $k\to\infty$, divide by $S_n$, send $n\to\infty$ and let $\lambda$ approach zero from both sides. Thus $b\cdot a_*=2mW_n+o(S_n)$. When $S_n$ is bounded the error is $O(1)$ directly by \eqref{eq:delta}. Integration by parts now gives
\[
        F_*-F_n(h)=m\,b\cdot a_*-\int_0^m t\, b^\top\calH(h\one+t b)b\,dt .
\]
Equations~\eqref{eq:quadratic} and \eqref{eq:match}, with domination from \eqref{eq:rows}, give the positive coefficient in \eqref{eq:next}. This proves Theorem~\ref{thm:D}.

\subsection{A sparse reversal}
Even a classical chain can reverse the sign predicted by extrapolating \eqref{eq:next} to all summable kernels. Set $g=0$, $h=10^{-4}$, and for $j\ge1$ put
\[
 R_j=2^{4^j},\qquad A_{R_j}=\kappa_j=2^{-2^j-10},\qquad
 A_r=0\quad\text{at other distances}.
\]
Then $L_A=\sum A_r<0.001$ and the single-site conditional law gives $0<m\le h+2L_A<0.003$. Along $n=R_j$,
\begin{equation}\label{eq:sparse}
 S_n\sim4n\kappa_j^2\to\infty,\qquad
 \sum_r\min(n,r)A_r^2\ge n\kappa_j^2 .
\end{equation}
Indeed the distance $R_j$ contributes $2\kappa_j$ at every site and future mass is $o(\kappa_j)$. Earlier terms affect at most $2R_{j-1}$ boundary sites, with $R_{j-1}=o(n\kappa_j^2)$. In fact $S_n\to\infty$ along the full sequence, since $S_n\ge\sum_{i=1}^n(\sum_{r\ge i} A_r)^2\ge R_j\kappa_j^2$ for $n\ge R_j$.

Write $a_i$ and $a_i^+$ for the free and plus means in an $n$-box. Then $0\le a_i\le m\le a_i^+$ and
\[
            \norm{m\one-a}_2\le\norm{a^+-a}_2\le\sqrt{S_n}/(1-2L_A).
\]
For the last inequality use the same uniform random numbers in ordered single-site heat-bath updates, taking a stationary coupling by Cesàro averaging. By the unit Lipschitz bound on $\tanh$, each mean difference is at most $b_i+\sum_{j\ne i}A_{|i-j|}(a_j^+-a_j)$. The matrix norm is at most $2L_A$.

Starting with $k$ independent free tiles, add cross bonds one at a time. GKS keeps the pair mean at least its independent-tile value $a_i a_j$, using periodic tile indices for $a$. Each gain is at least
\[
       \log(\cosh A_{j-i}+a_i a_j\sinh A_{j-i})
              \ge a_i a_j A_{j-i}+0.4 A_{j-i}^2 ,
\]
because the scalar second derivative $1-\tanh^2(\operatorname{arctanh}(a_i a_j)+t)$ exceeds $0.8$ throughout the relevant range. Use $a_i a_j\ge m^2-m[(m-a_i)+(m-a_j)]$, Cauchy--Schwarz and the incident weights $b_i$. Divide by $k$ and send $k\to\infty$ to obtain
\[
 np(h)-F_n(h)\ge m^2W_n-\frac{m S_n}{1-2L_A}
                         +0.4\sum_r\min(n,r)A_r^2 .
\]
By \eqref{eq:sparse} the right side eventually exceeds $m^2W_n+0.08 S_n$ on this subsequence. The individual distant bonds contribute a quadratic cost on the scale of the collective field response. Thus summability and divergent first moment alone do not determine the second term.

\subsection{Pressure on cubes}
Both surface arguments have a geometric formulation. On $\Lambda_n=[1,n]^d\cap\Z^d$ use a symmetric nonnegative summable $A(z)$, $A(0)=0$, each unordered pair counted once. Write $b_x=\sum_{y\notin\Lambda_n} A(y-x)$, $S_n=\sum_x b_x^2$ and
\[
 L_n(z)=n^d-\prod_{i=1}^d(n-|z_i|)_+,\quad
 W_n=\tfrac12\sum_z L_n(z)A(z),\quad
 E_n^{\rm cov}=\tfrac12\sum_z L_n(z)A(z)c(z).
\]
Here $c(z)$ refers to nonzero field. If $\sum_z\norm z_1 A(z)=\infty$, Theorem~\ref{thm:C} holds with $n^d p(0)$ in the deficit. Indeed $L_n(z)/n^{d-1}\to\norm z_1$ and is bounded by $\norm z_1$, so Fatou gives $W_n/n^{d-1}\to\infty$. Summability gives $W_n=o(n^d)$. Counting the $k^d$ tiles gives cross weight $k^dW_n-W_{kn}$. Use centered cubes for conditioning in the supremum metric. The fixed strips discarded in \eqref{eq:weak} and in the tiling now cost $O_R(n^{d-1})$ per tile, still negligible.

At $h\ne0$, \eqref{eq:next} holds with $n^d p(h)$ if $S_n/n^{d-1}\to\infty$ and $E_n^{\rm cov}=o(S_n)$. Indeed the indicator test for \eqref{eq:cov} on larger cubes gives $\sum_z c(z)<\infty$ by Fatou, and the cross count gives exactly the displayed covariance cost per tile. For \eqref{eq:quadratic}, the sum of the absolute field differences over any fixed offset $z$ is at most $\norm A_1$ times the size of the symmetric difference of the cube and its translate, by writing $b$ as a convolution with the exterior indicator. This is $O_z(n^{d-1})$ and controls squared differences as well since $b$ is bounded. All remaining strip errors in \eqref{eq:quadratic}--\eqref{eq:match} are $O_R(n^{d-1})$. In particular $\sup_z\norm z_1 A(z)<\infty$ gives $E_n^{\rm cov}=O(n^{d-1})$. These extensions concern only pressure.

\section*{Contributions}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}
\small\raggedright
\bibitem{Thouless} D.~J. Thouless. Long-range order in one-dimensional Ising systems. \emph{Phys. Rev.} \textbf{187} (1969), 732--733. \doi{10.1103/PhysRev.187.732}.
\bibitem{ACCN} M. Aizenman, J.~T. Chayes, L. Chayes and C.~M. Newman. Discontinuity of the magnetization in one-dimensional $1/|x-y|^2$ Ising and Potts models. \emph{J. Stat. Phys.} \textbf{50} (1988), 1--40. \doi{10.1007/BF01022985}.
\bibitem{PeiGap} Y.~R. Pei. A criterion for discontinuous transitions in one-dimensional percolation, Ising and Potts models. Preprint (2026). \doi{10.5281/zenodo.25583536}.
\bibitem{FT} K. Fukui and S. Todo. Order-$N$ cluster Monte Carlo method for spin systems with long-range interactions. \arxref{0802.0272v1} (2008).
\bibitem{Hum} S. Humeniuk. Thermal Kosterlitz--Thouless transitions in the $1/r^2$ long-range ferromagnetic quantum Ising chain revisited. \arxref{2006.15402v1} (2020).
\bibitem{WLCY} Q. Wang, Z. Li, K. Chen and Z. Yao. Onset of ferromagnetic order in Ising chains. \arxref{2611.41391v1} (2026).
\bibitem{BhJump} D. Bhattacharya. Universal critical jump for inverse-square Ising ferromagnets. \arxref{2610.36131v1} (2026).
\bibitem{BhScale} D. Bhattacharya. Universal critical relations and nonuniversal scaling in inverse-square Ising chains. \arxref{2611.11546v1} (2026).
\bibitem{Suzuki} M. Suzuki. Relationship between $d$-dimensional quantal spin systems and $(d+1)$-dimensional Ising systems. Equivalence, critical exponents and systematic approximants of the partition function and physical quantities. \emph{Prog. Theor. Phys.} \textbf{56} (1976), 1454--1469. \doi{10.1143/PTP.56.1454}.
\bibitem{FKG} C.~M. Fortuin, P.~W. Kasteleyn and J. Ginibre. Correlation inequalities on some partially ordered sets. \emph{Commun. Math. Phys.} \textbf{22} (1971), 89--103.
\bibitem{Holley} R. Holley. Remarks on the FKG inequalities. \emph{Commun. Math. Phys.} \textbf{36} (1974), 227--231. \doi{10.1007/BF01645980}.
\bibitem{GKS} D.~G. Kelly and S. Sherman. General Griffiths' inequalities on correlations in Ising ferromagnets. \emph{J. Math. Phys.} \textbf{9} (1968), 466--484.
\bibitem{ES} R.~G. Edwards and A.~D. Sokal. Generalization of the Fortuin--Kasteleyn--Swendsen--Wang representation and Monte Carlo algorithm. \emph{Phys. Rev. D} \textbf{38} (1988), 2009--2012. \doi{10.1103/PhysRevD.38.2009}.
\bibitem{Grimmett} G. Grimmett. \emph{The Random-Cluster Model}. Grundlehren der mathematischen Wissenschaften 333. Springer, 2006. \doi{10.1007/978-3-540-32891-9}.
\bibitem{PeiHeavy} Y.~R. Pei. Continuity of the magnetization in Ising chains heavier than the inverse square. Preprint (2026). \doi{10.5281/zenodo.25566658}.
\bibitem{LY} T.~D. Lee and C.~N. Yang. Statistical theory of equations of state and phase transitions. II. Lattice gas and Ising model. \emph{Phys. Rev.} \textbf{87} (1952), 410--419. \doi{10.1103/PhysRev.87.410}.
\bibitem{Raoufi} A. Raoufi. Translation-invariant Gibbs states of the Ising model: General setting. \emph{Ann. Probab.} \textbf{48} (2020), 760--777. \doi{10.1214/19-AOP1374}.
\bibitem{DGT} H. Duminil-Copin, C. Garban and V. Tassion. Long-range models in 1D revisited. \emph{Ann. Inst. Henri Poincaré Probab. Stat.} \textbf{60} (2024), 232--241. \doi{10.1214/22-AIHP1355}. Theorem numbering from \arxref{2011.04642v2}.
\bibitem{PeiCut} Y.~R. Pei. The critical density in one-dimensional inverse-square percolation. Preprint (2026). \doi{10.5281/zenodo.25536532}.
\end{thebibliography}
\end{document}